\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{mathpazo}

\usepackage{amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Smooth sums of squares and rank-one matrix curves},
  pdfauthor={Qingyun Zeng},
  pdfkeywords={Smooth sums of squares, rank-one matrix curves, Gram factorization}
}

\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[thm]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{{\mathbb R}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Span}{\operatorname{span}}

\begin{document}
\raggedbottom

\title[Smooth squares and rank-one curves]{Smooth sums of squares and rank-one matrix curves}

\author{Qingyun Zeng}
\address{Department of Mathematics,
  University of Pennsylvania, Philadelphia, PA 19104}
\email{qze@math.upenn.edu}

\date{December 21, 2026}

\begin{abstract}
Every nonnegative smooth function \(f\) on a nonempty open real interval
is a sum of squares of four smooth real functions, each flat at every
infinite-order zero of \(f\). We smooth Bony's finite-regularity factors
without changing their norm and glue them on alternating shells around
the set of flat zeros.

Let \(F\) be a smooth curve of real matrices of rank one on \((0,\delta)\).
If \(F\) extends smoothly and flatly to zero, then \(F=ab^{\mathsf T}\)
after shrinking \(\delta\). Both vectors are smooth off zero and extend
by zero to \(C^1\) curves. Their values and first derivatives decay
faster than every power at zero.

For a smooth positive semidefinite \(p\times p\) matrix curve flat at
zero and of constant positive rank off zero, we construct local Gram
factors with \(2p\) columns and rapid decay of the center jets through
any prescribed order. Finally, let \(G\) be a positive semidefinite
Hilbert--Schmidt curve, \(C^6\) through zero and smooth of rank one
off zero. If \(G\) decays faster than every power at zero, we obtain
\(G=CC^*\) on the original interval. The two columns of \(C\) are
\(C^2\), smooth off zero, and have the same decay through order two.
\end{abstract}

\maketitle

\tableofcontents

\section{Introduction}

A nonnegative smooth function need not have a \(C^2\) square root,
even when its only zero is infinitely flat
\cite[pp.~206--207]{Glaeser1963}.
For every integer \(m\geq1\), Bony proved that a nonnegative
\(C^{2m}\) function on an open real interval is a sum of two
\(C^m\) squares. The factors may depend on \(m\)
\cite[Theorem~1 and p.~620]{Bony2005}.
In their 2022 preprint, Korobenko and Sawyer asked whether every
nonnegative smooth function on the real line is a finite sum of
squares of smooth functions. They singled out functions whose only
zero is flat \cite[version~4, Section~1, pp.~1--2]{KorobenkoSawyer2023}
and returned to this special case in 2024
\cite[Section~1, p.~1250]{KorobenkoSawyer2024}.

\begin{theorem}[Four smooth squares]\label{thm:intro-four-squares}
Let \(I\subset\R\) be a nonempty open interval. Every nonnegative
\(f\in C^\infty(I)\) can be written as
\[
f=u_1^2+u_2^2+u_3^2+u_4^2
\]
with \(u_1,\ldots,u_4\in C^\infty(I)\), each flat at every
infinite-order zero of \(f\).
\end{theorem}

In Section~\ref{sec:scalar-squares} we use Bony's pairs of factors
on successive shells around the closed set of flat zeros, increasing
the differentiability order as the shells approach that set.
Lemma~\ref{lem:finite-zero-norm-density} lets us smooth each pair through
finite-order zeros while preserving its norm and the required derivative
estimates.
The even shells are pairwise disjoint, as are the odd ones. A square
partition of unity thus gives two smooth functions for each parity.

For a real rank-one matrix curve, write \(F=hnm^{\mathsf T}\) with
\(h>0\) and unit vectors \(n,m\). Even if \(F\) is smooth and flat at
zero, both directions can turn rapidly. We seek a splitting of \(h\)
that controls the derivatives of both vector factors.

\begin{theorem}[Rapid first-order factors]
\label{thm:intro-first-order}
Let \(p,q\geq1\), and let
\(F:(0,\delta)\to\R^{p\times q}\) be smooth and of rank one
everywhere, with a smooth-flat zero extension.
After shrinking \(\delta\), there are smooth vectors
\(a:(0,\delta)\to\R^p\), \(b:(0,\delta)\to\R^q\) such that
\[
F=ab^{\mathsf T},\qquad
|a|+|b|+|a'|+|b'|=O(x^N)
\quad\text{for every }N\geq0.
\]
Their zero extensions are \(C^1\), with zero first jets.
\end{theorem}

In Section~\ref{sec:first-order} we divide \(F\) by the square of a
common flat scalar divisor. For the quotient, differential identities
give intervals on which we can switch between two choices of amplitudes
with uniformly bounded first derivatives. Restoring the scalar divisor
gives the rapid decay. An example shows that rapid decay of \(F\) and
\(F'\) alone is insufficient. Choosing both factors smooth and flat
at zero is a separate regularity question.

For the right action of \(O(p)\) on real \(p\times p\) matrices,
the upper triangular entries of \(CC^{\mathsf T}\) generate the
invariant polynomials by Weyl's theorem
\cite[Theorem~3.1.1]{Nicolaescu2006}. These quadratics are independent
since the Gram matrices contain the positive definite cone.
Thus the lifting theorem of Parusi\'nski and Rainer
\cite[preprint pp.~5 and 7, Theorem~2]{ParusinskiRainer2016} gives \(C^1\)
Gram factors for \(C^2\) positive semidefinite matrix curves on
open real intervals.
In Section~\ref{sec:positive} we construct local Gram factors with
\(2p\) columns for smooth positive semidefinite \(p\times p\) curves
flat at zero and of constant positive rank off zero. For each center
and each prescribed order, we choose the factors anew to obtain rapid
decay of the jets at that center. In rank one, a scalar momentum gives
two columns with second-derivative control on the whole interval,
even for Hilbert-space ranges.

Here \(\mathcal L_2(H,K)\) denotes the Hilbert--Schmidt operators
between real Hilbert spaces, and \(^{*}\) denotes the adjoint.

\begin{theorem}[Positive rank-one Hilbert curves]
\label{thm:intro-positive-hilbert}
Let \(\mathcal H\) be any real Hilbert space, and let \(I\) be an
open real interval containing zero. Suppose
\[
G:I\longrightarrow\mathcal L_2(\mathcal H,\mathcal H)
\]
is self-adjoint and positive semidefinite, \(C^6\) on \(I\), smooth
off zero, and nonzero of rank one for \(x\ne0\). If
\(\|G(x)\|_{\rm HS}=O(|x|^N)\) for every \(N\geq0\), then there is
\[
C\in C^2(I;\mathcal L_2(\R^2,\mathcal H)),\qquad G=CC^*,
\]
smooth off zero, with
\[
\|C^{(j)}(x)\|_{\rm HS}=O(|x|^N)
\quad(j=0,1,2;\ N\geq0).
\]
The same two columns work on the original interval.
\end{theorem}

Section~\ref{sec:hilbert} proves Theorem~\ref{thm:intro-positive-hilbert}
by compressing the second jets to a space of dimension at most three.
A positive rank-one completion then gives a conditional factorization
for signed inputs.

Factorization questions also arise in studying relations among
smooth functions. Steffens discusses the flatness of coordinate
pullbacks in \cite[Proposition~4.0.2(2)(a), pp.~153--154]{Steffens2023}.
The planar projection gives a counterexample \cite{ZengPlanar2026}.

\subsection*{Notation}

All scalars and vector spaces are real. Vectors are columns, and
\(|\cdot|\) denotes the Euclidean or Hilbert-space norm. For finite
matrices, \(T\) and \(\mathsf T\) both denote the transpose; the
Frobenius inner product is
\(\langle A,B\rangle_{\rm F}=\operatorname{tr}(A^{\mathsf T}B)\).
We write \(\|\cdot\|_{\rm F}\) and \(\|\cdot\|_{\rm op}\) for the
Frobenius and operator norms, and \(\operatorname{Sym}_p^+(\R)\) for
the positive-semidefinite symmetric \(p\times p\) matrices, including
singular ones. The Hilbert--Schmidt norm \(\|\cdot\|_{\rm HS}\) agrees
with the Frobenius norm on finite matrices.

A value \(v(x)\) is \emph{rapidly small at zero} if
\(\|v(x)\|=O(|x|^N)\) for every integer \(N\geq0\).
A smooth function or curve is \emph{flat} at a point if its value
and all its derivatives vanish there. Such a point is an
\emph{infinite-order zero}. We call a curve \emph{smooth-flat}
if it is smooth and flat at zero. Taylor's formula then gives rapid
decay of every derivative. For a curve defined off zero, we apply
this terminology to its extension by zero.
We write \(D^j\) for the \(j\)-th derivative in the
real variable and \(J_a^m v\) for the Taylor polynomial of degree
at most \(m\) at \(a\).

\section{Four smooth squares on a real interval}
\label{sec:scalar-squares}

We first treat a function whose only zero is flat. In this
case we can smooth Bony's \(C^m\) factors on punctured annuli
by radial normalization.

\subsection{An isolated flat zero}

\begin{prop}[Smooth factors at an isolated flat zero]
\label{prop:isolated-norm-upgrade}
Let \(I\) be an open real interval containing zero. Suppose
\(f\in C^\infty(I)\) is nonnegative, flat at zero, and positive
elsewhere. Fix an integer \(N_0\geq1\). Assume that for every
\(m\geq1\) there are a neighborhood \(I_m\subset I\) of zero
and \(v_m\in C^m(I_m;\R^{N_0})\) with \(|v_m|^2=f\).
Then there is
\(u\in C^\infty(I;\R^{2N_0})\) such that
\begin{equation}
|u|^2=f,\qquad u^{(j)}(0)=0\quad(j\geq0).
\label{eq:isolated-norm-upgrade}
\end{equation}
The conclusion holds on the original interval, without
any compatibility assumption on the \(v_m\).
\end{prop}

\begin{proof}
Every available jet of \(v_m\) vanishes at zero.
Indeed, \(|v_m|=\sqrt f\) vanishes faster than any power
at zero, whereas a first nonzero Taylor coefficient of
order \(\ell\leq m\) would give
\(|v_m(x)|/|x|^\ell\to|v_m^{(\ell)}(0)|/\ell!>0\).
Taylor--Peano applied to \(v_m^{(j)}\) therefore gives
\(v_m^{(j)}(x)=o(|x|^{m-j})\) for \(j\leq m\);
at the top order, \(v_m^{(m)}(x)=o(1)\).

Choose one \(v_m\) for each \(m\), then choose positive
radii recursively so that \(r_1<1/4\),
\([-r_m,r_m]\subset I_m\), and
\begin{equation}
r_{m+1}\leq r_m/8,\qquad
|v_m^{(j)}(x)|\leq\tfrac12|x|^{m-j}
\quad(0<|x|\leq r_m,\ j\leq m).
\label{eq:isolated-peano}
\end{equation}
We fix all radii before choosing the smooth approximations.

Fix a smooth nondecreasing step \(\eta:\R\to[0,1]\),
zero on \((-\infty,5/8]\) and one on \([3/4,\infty)\).
For \(r\geq0\), set
\[
\begin{aligned}
S_m(r)&=\sin\bigl(\tfrac\pi2\eta(r/r_m)\bigr),
& C_m(r)&=\cos\bigl(\tfrac\pi2\eta(r/r_m)\bigr),\\
\chi_0(r)&=S_1(r),
& \chi_m(r)&=C_m(r)S_{m+1}(r)\quad(m\geq1).
\end{aligned}
\]
The scale separation implies \(S_{m+1}=1\) wherever
\(S_m\ne0\). Hence
\begin{equation}
\chi_m^2=S_{m+1}^2-S_m^2\quad(m\geq1),
\qquad \sum_{m\geq0}\chi_m^2=1\quad(r>0).
\label{eq:isolated-square-partition}
\end{equation}
The sum telescopes to one, since \(S_m(r)\) is eventually
one at each fixed \(r>0\).
For \(m\geq1\),
\[
\supp\chi_m\subset
[5r_{m+1}/8,3r_m/4],
\qquad
\supp\chi_0\subset[5r_1/8,\infty).
\]
The inequality
\[
3r_{m+2}/4\leq3r_{m+1}/32<5r_{m+1}/8
\]
shows that same-parity support closures are disjoint,
including that of the outer block \(\chi_0\).

For each fixed \(j\) there is an \(A_j\), independent
of \(m\) and all radius ratios, such that
\[
|\chi_m^{(j)}(r)|\leq A_jr^{-j}.
\]
Indeed, \(r\asymp r_m\) and \(S_{m+1}=1\) on the outer
transition band, while \(r\asymp r_{m+1}\) and \(C_m=1\)
on the inner one. These bands are disjoint, so Leibniz
terms differentiating both factors vanish, and every
positive-order derivative vanishes on the plateau
between them.

Let
\[
a_m=5r_{m+1}/8,\qquad b_m=3r_m/4,\qquad
K_m=\{x:a_m\leq|x|\leq b_m\}.
\]
On a collar of \(K_m\) in \(I_m\setminus\{0\}\),
\(w_m=v_m/\sqrt f\) is a \(C^m\) map into the unit sphere.
Cut off on a larger collar and mollify to obtain a smooth
\(q_m\) arbitrarily close to \(w_m\) in \(C^m\). For \(C^0\)
error below \(1/4\), the segments joining \(q_m\) to \(w_m\)
lie in \(3/4\leq|z|\leq5/4\). By the chain and product rules,
\[
h_m=\sqrt f\,q_m/|q_m|
\]
is smooth near \(K_m\), satisfies \(|h_m|^2=f\), and
approximates \(v_m\) in \(C^m(K_m)\). Choose \(q_m\) so that
\[
\max_{j\leq m}\sup_{K_m}|h_m^{(j)}-v_m^{(j)}|
<\tfrac14a_m^m.
\]
Since \(a_m\leq|x|<1\) on \(K_m\), this
error bound and \eqref{eq:isolated-peano} give
\[
|h_m^{(j)}(x)|\leq|x|^{m-j}
\qquad(x\in K_m,\ j\leq m).
\]

Put \(h_0=\sqrt f\,e_1\) on \(I\setminus\{0\}\),
and let
\(U_m(x)=\chi_m(|x|)h_m(x)\), extended by zero
outside the support of the cutoff. Each \(h_m\) is
defined on a neighborhood of that support, so these
extensions are smooth. Every fixed \(U_m\), including
\(U_0\), vanishes on a neighborhood of zero.
For \(m\geq\max\{1,k\}\), Leibniz gives
\begin{equation}
|D^kU_m(x)|
\leq\sum_{j=0}^k\binom{k}{j}A_j
 |x|^{-j}|x|^{m-k+j}
=L_k|x|^{m-k},
\label{eq:isolated-annular-estimate}
\end{equation}
with \(L_k\) independent of \(m\) and the radii.
The absolute value in the cutoff only introduces
signs when \(x<0\).

Define the two parity groups on the punctured interval by
\[
g_{\rm ev}=\sum_{m\ {\rm even}}U_m,\qquad
g_{\rm odd}=\sum_{m\ {\rm odd}}U_m,
\]
and set both to zero at zero.
Both sums are locally finite off zero, and same-parity
support closures are disjoint.
Given \(k,N\), take \(M\geq k+N\). If
\(0<|x|<5r_{M+1}/8\), all terms of index at most
\(M\) vanish with their derivatives, including the
finitely many terms with \(k>m\).
Every remaining term satisfies
\eqref{eq:isolated-annular-estimate}, so
\[
|D^kg_{\rm ev}(x)|+|D^kg_{\rm odd}(x)|
\leq2L_k|x|^N.
\]

For each \(k\geq1\), both the \(k\)-th derivative off zero
and the difference quotient of the preceding derivative
at zero tend to zero. Induction gives smooth extensions
flat at zero.

Finally, disjoint supports within each group and
\eqref{eq:isolated-square-partition} give
\[
|g_{\rm ev}|^2+|g_{\rm odd}|^2
=\sum_m\chi_m(|x|)^2f(x)=f(x).
\]
The identity also holds at zero. Set
\(u=(g_{\rm ev},g_{\rm odd})\).
For \(|x|\geq3r_1/4\) only \(U_0=\sqrt f\,e_1\) remains.
Thus the construction covers all of \(I\), even when the
interval is asymmetric or unbounded.
\end{proof}

\begin{cor}[Four smooth squares at a sole flat zero]
\label{cor:isolated-four-squares}
Every nonnegative \(f\in C^\infty(I)\) that is flat at
zero and positive elsewhere has
\[
f=u_1^2+u_2^2+u_3^2+u_4^2
\]
on \(I\), with all \(u_i\) smooth and flat at zero.
\end{cor}

\begin{proof}
For each finite \(m\), Bony's theorem
\cite[Theorem~1, p.~619]{Bony2005} gives
\(v_m\in C^m(I;\R^2)\) with \(|v_m|^2=f\).
Apply Proposition~\ref{prop:isolated-norm-upgrade}
with \(N_0=2\).
\end{proof}

For a general zero set, an annulus may contain finite-order
zeros. We need an approximation that preserves the norm
through these zeros.

\subsection{Norm-preserving approximation at finite-order zeros}

\begin{lem}[Norm-preserving approximation]
\label{lem:finite-zero-norm-density}
Let \(m\geq0\) be an integer, let \(K\) be a compact subset of an open
real interval, and let \(f\geq0\) be smooth on a
neighborhood of a compact collar of \(K\).
Suppose every zero on a slightly larger collar has
finite order. If \(v\) is an \(\R^2\)-valued \(C^m\)
function there with \(|v|^2=f\), then for every
\(\varepsilon>0\) there is a smooth \(\R^2\)-valued
function \(w\) near \(K\) such that
\begin{equation}
|w|^2=f,\qquad
\|w-v\|_{C^m(K)}<\varepsilon.
\label{eq:finite-zero-norm-density}
\end{equation}
Two components suffice, independently of \(m\), the number
of zeros, and their orders.
\end{lem}

\begin{proof}
Choose a collar of \(K\) consisting of finitely many open intervals
with compact closure in the given domain. Its closure contains
only finitely many zeros, since a limit of distinct zeros would
have infinite order. On each component choose a smooth signed
square root \(\sigma\) of \(f\). In a coordinate \(t\) centered
at a zero, \(f=t^{2\ell}b(t)\) with \(b>0\), so
\(\sigma=t^\ell\beta(t)\) with \(\beta(0)\ne0\).
Thus the sign relative to \(\sqrt f\) reverses precisely when
\(\ell\) is odd. We modify \(v\) near each zero to make
\(v/\sigma\) smooth there while preserving \(|v|^2=f\).

First suppose \(\ell\leq m\). By the norm identity,
the derivatives of \(v\) below order \(\ell\) vanish at
zero, so its Taylor polynomial factors as
\(J_0^mv=t^\ell p\).
The Taylor--Peano remainder and \(|v|^2=\sigma^2\)
imply
\[
|p|^2-\beta^2=o(|t|^{m-\ell}).
\]
This smooth difference has zero jet through order \(m-\ell\).
Normalizing the truncated quotient therefore gives
\begin{equation}
c=J_0^{m-\ell}(p/\beta),\qquad
q=c/|c|,\qquad h=\sigma q,\qquad
J_0^mh=J_0^mv.
\label{eq:finite-zero-matched-jet}
\end{equation}
Here \(|c(0)|=1\), so the normalization is smooth near
zero. The quotient retains the sign of \(\beta(0)\);
for instance, when \(\ell=m\), \(q=p(0)/\beta(0)\).

Set \(R=v-h\). On
\(\mathcal A_\delta=\{\delta/2\leq|t|\leq\delta\}\), use the
scaled norm
\[
\|z\|_{m,\delta}
=\max_{j\leq m}\delta^j
                 \sup_{\mathcal A_\delta}|D^jz|.
\]
Taylor--Peano and the reciprocal product rule give
\begin{equation}
\begin{aligned}
\|\sigma\|_{m,\delta}&\leq C\delta^\ell,
&\|\sigma^{-1}\|_{m,\delta}&\leq C\delta^{-\ell},\\
\|v/\sigma\|_{m,\delta}&\leq C,
&\|R/\sigma\|_{m,\delta}
 &\leq C\omega(\delta)\delta^{m-\ell},
\end{aligned}
\label{eq:finite-zero-scaled-estimate}
\end{equation}
where \(\omega(\delta)\to0\). For the third bound,
use \(v/\sigma=q+R/\sigma\) and \(\ell\leq m\).

Choose a fixed rescaled smooth cutoff
\(\gamma_\delta\), one near the inner half-ball and
zero near the outer boundary, with
\(|D^j\gamma_\delta|\leq C_j\delta^{-j}\).
On the annulus put
\[
u=v/\sigma,\qquad E=-\gamma_\delta R/\sigma,\qquad
w_\delta=\sigma N(u+E),\qquad N(z)=z/|z|.
\]
Use \(h\) in the inner ball and \(v\) outside.
These definitions agree near the seams, where the
cutoff is constant, and the norm identity is exact.
For small \(\delta\), \(\|E\|_{m,\delta}\leq1/4\), so
the segments from \(u\) to \(u+E\) lie in
\(1/2\leq|z|\leq2\), where \(N\) is smooth.

After the rescaling \(t=\delta s\), both normalization
inputs have \(C^m\) norms on a fixed annulus bounded
independently of \(\delta\). From
\[
N(u+E)-N(u)=\int_0^1DN(u+\tau E)E\,d\tau
\]
and the product and chain rules, normalization
has a uniform \(C^m\) Lipschitz constant there.
Multiplication by \(\sigma\) then gives, on the annulus,
\begin{equation}
|D^j(w_\delta-v)|
\leq C\omega(\delta)\delta^{m-j},\qquad j\leq m.
\label{eq:finite-zero-surgery-error}
\end{equation}
In the inner ball, this estimate follows from the zero
\(m\)-jet of \(R\); outside, the error is zero.

Now suppose \(\ell>m\geq1\). Both \(v\) and
\(\sigma\) have zero \(m\)-jets. For
\(s\in[1/4,2]\), define the unit curves
\begin{equation}
u_\delta^\pm(s)=\frac{v(\pm\delta s)}{\sigma(\pm\delta s)},
\qquad
\|u_\delta^\pm\|_{C^m([1/4,2])}\leq
A_\delta:=1+C\omega_v(2\delta)\delta^{m-\ell},
\label{eq:finite-zero-high-order-profile}
\end{equation}
where \(\omega_v(t)\to0\). The reciprocal product
rule gives this bound from the zero \(m\)-jet of
\(v\). Here \(A_\delta\geq1\), but it need not
stay bounded. Interpolation gives the needed graded
bound
\begin{equation}
\|D_s^ju_\delta^\pm\|_{C^0([1/2,1])}
\leq C_m A_\delta^{j/m},\qquad 0\leq j\leq m.
\label{eq:finite-zero-graded-interpolation}
\end{equation}

To prove it, suppose
\(\|\varphi\|_\infty\leq1\) and
\(\|\varphi^{(m)}\|_\infty\leq A\), \(A\geq1\),
on \([1/4,2]\), and set \(h=A^{-1/m}\).
For \(m\geq2\) and \(s\in[1/2,1]\), interpolate
each component at \(m\) equally spaced nodes of
\([s,s+h]\subset[1/4,2]\) by a polynomial \(P\)
of degree \(m-1\). Scaling gives
\(|P^{(j)}(s)|\leq C_mh^{-j}\).
Each scalar remainder has \(m\) zeros, so repeated
Rolle's theorem and integration give
\[
|(\varphi-P)^{(j)}(s)|\leq C_mh^{m-j}A.
\]
Thus \(|\varphi^{(j)}(s)|\leq C_mA^{j/m}\);
the case \(m=1\) is immediate. Applied to the unit
curves, this proves
\eqref{eq:finite-zero-graded-interpolation}.

Choose \(C^m\) angular lifts
\[
u_\delta^\pm=(\cos\theta_\delta^\pm,\sin\theta_\delta^\pm),
\qquad \theta_\delta^\pm(1/2)\in(-\pi,\pi].
\]
The identity \(\theta'=\det(u,u')\) and
\eqref{eq:finite-zero-graded-interpolation} imply
\[
|D_s^j\theta_\delta^\pm|\leq C_mA_\delta^{j/m}
\quad(1\leq j\leq m),\qquad
|\theta_\delta^\pm|\leq C_mA_\delta^{1/m}.
\]
Let \(\zeta\) be smooth, zero for \(s\leq5/8\)
and one for \(s\geq7/8\). With
\(e(\theta)=(\cos\theta,\sin\theta)\), put
\begin{equation}
w_\delta(\pm\delta s)
=\sigma(\pm\delta s)e\bigl(\zeta(s)\theta_\delta^\pm(s)\bigr)
\quad(1/2\leq s\leq1).
\label{eq:finite-zero-angular-surgery}
\end{equation}
Use \(\sigma e_1\) in the inner ball and \(v\)
outside. The definitions agree on open overlaps
at both seams, and the positive and negative sides
share the smooth inner germ. The squared norm remains
exactly \(f\).

For \(1\leq j\leq m\), each derivative of
\(\zeta\theta_\delta^\pm\) has the same graded
bound \(C_mA_\delta^{j/m}\); the Leibniz term with the
undifferentiated angle is controlled by \(A_\delta^{1/m}\).
Fa\`a di Bruno therefore bounds the \(j\)-th
derivative of \(e(\zeta\theta_\delta^\pm)\) by
\(C_mA_\delta^{j/m}\); its value has norm one.
The product rule gives, on \(|t|\leq\delta\),
\begin{equation}
|D_t^jw_\delta|
\leq C_m\delta^{\ell-j}A_\delta^{j/m}
\leq C_m\delta^{\ell-m}A_\delta
\leq C_m\bigl(\delta^{\ell-m}+\omega_v(2\delta)\bigr)
\longrightarrow0,\qquad j\leq m.
\label{eq:finite-zero-angular-error}
\end{equation}
The second inequality uses \(\delta\leq1\),
\(j\leq m\), and \(A_\delta\geq1\).
Thus the excess vanishing order absorbs the cutoff losses
on both sides even when \(A_\delta\) is unbounded.
Since \(v\) also tends to zero in \(C^m\) on the shrinking
ball, the modification is arbitrarily small in \(C^m\).
The constants may depend on the local data and on \(m\).

In the remaining case \(m=0\), use continuous angular
lifts on the two transition intervals, with the same
inner germ \(\sigma e_1\). Since
\(|w_\delta-v|\leq2|\sigma|\), the approximation error
tends uniformly to zero on the shrinking ball.

Apply these local modifications on disjoint balls
around the finitely many zeros, with total \(C^m\)
error below \(\varepsilon/2\); choose the balls with
compact closure in their open domains. The resulting
factor \(\widetilde v\) has exact norm, and
\(U=\widetilde v/\sigma\) extends to a \(C^m\)
unit map, smooth near every zero.
On a smaller compact collar, ordinary mollification
followed by radial normalization approximates \(U\) by
a smooth unit map \(\widetilde U\), arbitrarily closely
in \(C^m\). First require value error below \(1/4\),
then make the error after multiplication by the
fixed \(\sigma\) smaller than \(\varepsilon/2\).
The function \(w=\sigma\widetilde U\) proves
\eqref{eq:finite-zero-norm-density}.
\end{proof}

\subsection{General zero sets}

We now replace the annuli by distance shells around the closed
set of infinite-order zeros.

\begin{thm}[Four smooth squares on a real interval]
\label{thm:global-four-squares}
Let \(I\) be a nonempty open real interval. Every
nonnegative \(f\in C^\infty(I)\) admits
\begin{equation}
f=\sum_{i=1}^4u_i^2,\qquad u_i\in C^\infty(I).
\label{eq:global-four-squares}
\end{equation}
Each \(u_i\) is flat at every infinite-order
zero of \(f\).
\end{thm}

\begin{proof}
\emph{Compact reduction.}
We first reduce to a compactly supported function
on the line without increasing the number of squares.
Map \(I\) diffeomorphically to \((-1,1)\), and write
the transformed function as \(F\).
Choose a nonnegative partition of unity \((\psi_\nu)\) with one
compact interior piece and dyadic collars at both
endpoints. Give the interior piece weight one. Index the
collars at each end by scale \(\nu\), suppressing the endpoint
in the notation. Choose \(c_\nu>0\) on each collar so that
the derivatives through order
\(\nu\) of \(c_\nu\psi_\nu\) and \(c_\nu\psi_\nu F\)
are bounded in absolute value by \(2^{-\nu^2}\).
For the locally finite positive sum
\(w=\sum c_\nu\psi_\nu\), both \(w\) and \(wF\) are
then smooth-flat at the endpoints. Indeed, at distance
comparable to \(2^{-n}\), only a bounded number of
indices \(\nu=n+O(1)\) occur. Thus
\[
g=w^2F=w(wF),
\]
extended by zero, is smooth, nonnegative, and
supported in \([-1,1]\). Four squares for \(g\)
give four for \(F\) by division by the same positive
\(w\). Flatness at interior zeros is preserved.
The zero function is immediate.

\emph{Distance shells.}
Let \(E\) be the closed set of infinite-order zeros
of \(g\), containing \(\R\setminus(-1,1)\).
On every component \(J=(l,r)\) of \(\R\setminus E\),
called a gap, define
\begin{equation}
\Delta(x)=\frac{(x-l)(r-x)}{r-l},\qquad
\tfrac12\dist(x,E)\leq\Delta(x)\leq\dist(x,E),
\qquad
|D^j\Delta|\leq C_j\Delta^{1-j}.
\label{eq:global-regularized-distance}
\end{equation}
Indeed, \(|\Delta'|\leq1\),
\(|\Delta''|=2/|J|\leq1/(2\Delta)\), and higher
derivatives vanish on the gap. Set \(\Delta=0\) on \(E\).
This regularized distance is globally continuous
and smooth on each gap.

For each \(m\geq1\), Bony's theorem gives a global
\(v_m\in C^m(\R;\R^2)\) with \(|v_m|^2=g\)
\cite[Theorem~1, p.~619]{Bony2005}.
Its support lies in \(\supp g\), and its available
jets vanish on all of \(E\), by the Taylor argument
in the proof of
Proposition~\ref{prop:isolated-norm-upgrade}.
Expand at a nearest point of \(E\). Uniform continuity of
the top derivative on a fixed compact interval gives radii with
\begin{equation}
\begin{gathered}
r_1<1/4,\qquad r_{m+1}\leq r_m/8,\\
|D^jv_m(x)|\leq\tfrac12\Delta(x)^{m-j}
\quad(0<\Delta(x)\leq r_m,\ j\leq m).
\end{gathered}
\label{eq:global-shell-smallness}
\end{equation}
A top-derivative tolerance \(2^{-m-1}\) absorbs
the comparison \(\dist(x,E)\leq2\Delta(x)\).
By compact support, these estimates are uniform along
the entire flat set.

Use the scalar square partition
\eqref{eq:isolated-square-partition} with these
radii, now composed with \(\Delta\).
Fa\`a di Bruno and
\eqref{eq:global-regularized-distance} give
\[
|D^j(\chi_m\circ\Delta)|\leq A_j\Delta^{-j},
\]
uniformly in the gap lengths, radii, and their
ratios: a term with \(a\) first and \(b\) second
derivatives of the distance has \(a+2b=j\) and total
distance loss \(\Delta^{-j}\).

\emph{Smooth factors on the shells.}
For \(m\geq1\), the shell
\[
K_m=\{5r_{m+1}/8\leq\Delta\leq3r_m/4\}
\]
is compact and disjoint from \(E\). Since the
regularized distance is at most a quarter of the gap
length, a gap meeting the shell has length at least
\(4(5r_{m+1}/8)\); hence only finitely many gaps meet
it. A compact collar of the shell in their union
contains only finitely many zeros of \(g\), all of
finite order.
With these radii fixed, apply
Lemma~\ref{lem:finite-zero-norm-density} with final \(C^m\) error below
\(\tfrac14(5r_{m+1}/8)^m\).
As in the isolated case, it gives a smooth
\(\R^2\)-valued \(h_m\) near \(K_m\) with
\[
|h_m|^2=g,\qquad
|D^jh_m|\leq\Delta^{m-j}\quad(j\leq m).
\]
Empty shells contribute zero.

The finite-order zeros are locally finite on each
gap of \(E\), so sign propagation along each gap gives
a smooth signed root \(\sigma_*\) on the entire gap.
For the outer block take \(h_0=(\sigma_*,0)\).
The outer cutoff has compact support disjoint from
\(E\), so the signed root \(\sigma_*\) is used only on
the open gaps.

\emph{Extension across the flat set.}
Set \(U_m=(\chi_m\circ\Delta)h_m\), extended by zero
outside the support of its cutoff, and sum into the
two \(\R^2\)-valued parity groups
\[
G_{\rm ev}=\sum_{m\ {\rm even}}U_m,\qquad
G_{\rm odd}=\sum_{m\ {\rm odd}}U_m.
\]
Each \(U_m\) is smooth, and the sums are locally
finite off \(E\). Same-parity support closures
are disjoint, because the corresponding scalar supports
are disjoint and \(\Delta\) is continuous.
For \(m\geq\max\{1,k\}\), Leibniz gives
\begin{equation}
|D^kU_m|\leq L_k\Delta^{m-k},\qquad
|D^kG_{\rm ev}|+|D^kG_{\rm odd}|
\leq C_{k,N}\dist(x,E)^N
\quad\text{near }E.
\label{eq:global-shell-decay}
\end{equation}
For the second estimate, move close enough to \(E\)
to avoid the finitely many low-index supports, leaving
only terms with \(m\geq k+N\).
The outer block vanishes on a neighborhood of \(E\).

At each \(z\in E\), the bound \(\dist(x,E)\leq|x-z|\)
makes the difference quotients tend to zero at every order,
by induction as in the isolated case. Both groups thus extend
by zero to smooth maps flat on \(E\).
There are no same-group cross terms, so
\[
|G_{\rm ev}|^2+|G_{\rm odd}|^2
=\sum_m\chi_m(\Delta)^2g=g.
\]
Returning to \(I\) yields the required four functions.
\end{proof}

\section{Rank-one factors with rapid first-order decay}
\label{sec:first-order}

We first divide out a common flat scalar. Estimates for the two
polar directions then let us choose a single pair of factors on a
punctured neighborhood.

\subsection{A common scalar flat divisor}

The common flat divisor lemma appears in
Tougeron--Merrien \cite[p.~183]{TougeronMerrien1970} and
Nagel \cite[Theorem~1]{Nagel1973}.
We give a direct construction for a finite family at one point.

\begin{lem}[Slow denominator]\label{lem:slow-denominator}
Let \(A_1,A_2,\ldots:(0,1]\to[0,\infty)\) be arbitrary functions such that
\[
t^{-N}A_\nu(t)\longrightarrow0
\]
for every \(\nu\) and \(N\).  There is
\(r\in C^\infty([0,1])\) satisfying
\[
r(0)=0,\qquad r(t)>0\quad(0<t\leq1),
\]
and flat at zero, such that
\begin{equation}
t^{-N}\frac{A_\nu(t)}{r(t)^s}\longrightarrow0
\label{eq:slow-denominator}
\end{equation}
for every \(\nu,N\), and \(s\geq1\).
\end{lem}

\begin{proof}
Write \(t=e^{-u}\). Choose \(T_k\to\infty\), with
\(T_{k+1}>T_k+1\), so that
\[
A_\nu(e^{-u})\leq e^{-4k^2u}
\]
for \(\nu\leq k\) and \(u\geq T_k\). Let \(\lambda\) equal \(1\)
up to \(T_1\) and \(k\) on \([T_k,T_{k+1}-1]\).
On \([T_{k+1}-1,T_{k+1}]\), interpolate from \(k\) to \(k+1\)
using translates of a fixed smooth step. All positive-order
derivatives of \(\lambda\) are then bounded.
Set
\[
r(e^{-u})=e^{-u\lambda(u)}.
\]
For fixed \(\nu,N,s\), the quotient in
\eqref{eq:slow-denominator} is eventually bounded by
\[
\exp\bigl((-4k^2+s(k+1)+N)u\bigr),
\]
which tends to zero.  Since \(\lambda(u)\to\infty\),
\(\lambda(u)=O(u)\), and its positive-order derivatives are bounded,
repeatedly using \(\partial_t=-e^u\partial_u\) shows that \(r\) and all of
its derivatives vanish faster than every power of \(t\).
\end{proof}

\begin{lem}[Finite-family flat division]
\label{lem:scalar-flat-division}
Let \(I\) be an open real interval containing zero, let \(\ell\geq1\),
and let \(f_1,\ldots,f_\ell\in C^\infty(I)\) be flat at zero.
There is a nonnegative \(\rho\in C^\infty(I)\), flat at zero and
positive on \(I\setminus\{0\}\), such that every \(f_i/\rho\),
defined off zero, extends smoothly and flatly by zero.
\end{lem}

\begin{proof}
Choose \(0<t_0<1\) with \([-t_0,t_0]\subset I\). For each
integer \(p\geq0\), put
\[
A_p(t)=\max_{1\leq i\leq\ell}
       \sup_{0<|x|\leq t}|f_i^{(p)}(x)|
\quad(0<t\leq t_0),
\]
and extend \(A_p\) constantly to \((t_0,1]\).
Taylor's formula at zero shows that \(t^{-N}A_p(t)\to0\)
for every \(p,N\).
Apply Lemma~\ref{lem:slow-denominator} to the resulting countable
family. Extend the denominator \(r\) smoothly and positively for \(t>1\),
and set \(\rho(x)=r(|x|)\) for \(x\ne0\), \(\rho(0)=0\).
Flatness of \(r\) gives smooth flatness of \(\rho\) at zero.

Near zero, \(0<\rho\leq1\), and the derivatives of \(\rho\)
are bounded. Repeated differentiation of the reciprocal gives
\[
\bigl|D^q(\rho^{-1})\bigr|
\leq C_q\rho^{-(q+1)}.
\]
Every term in \(D^k(f_i/\rho)\) is therefore bounded by a
constant times \(A_p(|x|)/r(|x|)^{q+1}\), with \(p+q=k\).
Each term is rapidly small by \eqref{eq:slow-denominator}.
The difference quotients at zero therefore tend to zero at every
order, so each quotient extends smoothly and flatly by zero.
\end{proof}

\subsection{Polar notation and compatibility}

On a punctured interval, write a nonzero rank-one curve as
\[
F=hnm^{\mathsf T},\qquad
h=\|F\|_{\rm F}>0,\qquad |n|=|m|=1.
\]
The projector transport in Proposition~\ref{prop:bounded-rank-one-lift}
gives smooth unit directions \(n\in\R^p\), \(m\in\R^q\) on the
punctured interval. Let
\[
P_n=I_p-nn^{\mathsf T},\qquad P_m=I_q-mm^{\mathsf T}
\]
be the orthogonal projections onto their complements. We use the
polar data only off zero.

\begin{prop}[Automatic rank-one compatibility]
\label{prop:rank-one-compat}
Suppose \(F=hnm^{\mathsf T}\) on \((0,\varepsilon)\) has the smooth
polar data above and a smooth-flat zero extension. Then
\[
|h'|,\qquad h|n'|,\qquad h|m'|,\qquad h|n'||m'|
\]
are each \(O(x^N)\) as \(x\to0^+\), for every \(N\).
\end{prop}

\begin{proof}
Differentiating \(|n|^2=|m|^2=1\) gives \(n^{\mathsf T}n'=m^{\mathsf
T}m'=0\), so \(P_nn'=n'\) and \(P_mm'=m'\). By the product rule,
\[
F'=h'nm^{\mathsf T}+hn'm^{\mathsf T}+hn(m')^{\mathsf T}.
\]
The three summands are orthogonal since
\(\langle XY^{\mathsf T},ZW^{\mathsf T}\rangle_{\mathrm F}
=(X^{\mathsf T}Z)(Y^{\mathsf T}W)\). Thus
\[
\|F'\|_{\mathrm F}^2=(h')^2+h^2|n'|^2+h^2|m'|^2.
\]
The first three bounds follow from rapid decay of \(F'\).
Differentiating once more gives
\[
F''=h''nm^{\mathsf T}+2h'n'm^{\mathsf T}+2h'n(m')^{\mathsf T}
+hn''m^{\mathsf T}+2hn'(m')^{\mathsf T}+hn(m'')^{\mathsf T}.
\]
The projections annihilate all terms with left factor \(n\) or
right factor \(m\), leaving
\[
P_nF''P_m=2h\,n'(m')^{\mathsf T},
\qquad
2h|n'||m'|=\|P_nF''P_m\|_{\mathrm F}\le\|F''\|_{\mathrm F}=O(x^N)
\]
for every \(N\).
\end{proof}

\begin{prop}[Automatic radial first-jet compatibility]
\label{prop:radial-first-jet}
In the setting of Proposition~\ref{prop:rank-one-compat}, put
\[
u=|n'|,\qquad v=|m'|,\qquad U=\max(1,u),\qquad V=\max(1,v).
\]
Then, pointwise on the punctured interval,
\[
|h'|\min(U,V)\le
\|F'\|_{\mathrm F}+\|F''\|_{\mathrm F}
+\frac16\|F'''\|_{\mathrm F}.
\]
Consequently both \(hUV\) and \(|h'|\min(U,V)\) are \(O(x^N)\) for every
\(N\).
\end{prop}

\begin{proof}
The second- and third-order product rules give
\begin{align*}
C_n:=P_nF''m&=2h'n'+hP_nn'',\\
C_m:=n^{\mathsf T}F''P_m
&=2h'(m')^{\mathsf T}+h(P_mm'')^{\mathsf T},\\
T:=P_nF'''P_m
&=6h'n'(m')^{\mathsf T}
+3h(P_nn'')(m')^{\mathsf T}+3hn'(P_mm'')^{\mathsf T}.
\end{align*}
Eliminating the projected second derivatives gives
\[
6h'n'(m')^{\mathsf T}
=3C_n(m')^{\mathsf T}+3n'C_m-T.
\]
If \(u,v\ge1\), take Frobenius norms and divide by
\(6\max(u,v)\). This gives
\[
|h'|\min(u,v)
\le\frac12|C_n|+\frac12|C_m|+\frac16\|T\|_{\mathrm F}
\le\|F''\|_{\mathrm F}+\frac16\|F'''\|_{\mathrm F}.
\]
If \(\min(u,v)<1\), then \(\min(U,V)=1\) and
\(|h'|\le\|F'\|_{\mathrm F}\) by
Proposition~\ref{prop:rank-one-compat}. Combining the cases proves the
estimate, including points where a direction has zero derivative.
The calculation requires \(C^3\) regularity only on the punctured
interval; \(h\) need not extend smoothly to the endpoint.

Flatness of \(F\) now gives rapid decay of \(|h'|\min(U,V)\).
The earlier estimates for \(h,hu,hv,huv\), together with
\(UV=\max(1,u,v,uv)\), give the assertion for \(hUV\).
\end{proof}

\subsection{Safe transitions and a bounded lift}

To switch amplitudes with bounded derivative, we need both choices
to have bounded cost on an interval of fixed length in the
rescaled variable.

\begin{lem}[Uniform safe windows]\label{lem:gauge-safe-window}
Let \(J\) be an open interval, let \(P,Q\ge0\) be locally Lipschitz,
and let \(Z\) be \(C^1\). Write dots for derivatives on \(J\), and put
\(\epsilon=10^{-4}\). Suppose, almost everywhere,
\begin{equation}
\begin{aligned}
\dot P&=-\tfrac32 ZP+e_P,&
\dot Q&=-\tfrac32 ZQ+e_Q,\\
\dot Z&=P^2+Q^2-\tfrac12 Z^2+e_0,&
|e_P|,|e_Q|,|e_0|&\le\epsilon.
\end{aligned}
\label{eq:gauge-controlled-system}
\end{equation}
Set \(c_P=P^2+|Z|P,\ c_Q=Q^2+|Z|Q\), and assume
\(\min(c_P,c_Q)\le\epsilon\) everywhere. Between any two points
\(\tau_1<\tau_2\) in opposite sets
\[
E_P=\{c_P\ge1\},\qquad E_Q=\{c_Q\ge1\},
\]
there is \(\tau_*\) for which
\[
[\tau_*-1/100,\tau_*+1/100]\Subset(\tau_1,\tau_2),
\qquad
P,Q\le\tfrac1{50},\quad |Z|\le\tfrac{413}{100}
\]
throughout the displayed window. In particular, both costs are at most
\(83/1000\) there.
\end{lem}

\begin{proof}
The sets \(E_P,E_Q\) are disjoint. Since \(r\mapsto r^2+|Z|r\)
is strictly increasing for \(r\ge0\), \(P-Q\) changes sign between
the two endpoints. Thus \(P=Q\) at some intermediate \(\tau_0\),
where both costs are at most \(\epsilon\).
If \(|Z(\tau_0)|\le4\), this gives \(P,Q\le1/100\).

Suppose \(Z(\tau_0)>4\). Move forward while \(Z>4\), stopping if
either cost reaches \(1\) or we reach the later bad point. While both
costs are at most \(1\), put \(k_P=ZP\). Then
\[
\dot k_P=Ze_P+P(P^2+Q^2+e_0)-2Z^2P
\le Z(\epsilon-k_P),
\]
because \(P^2+Q^2+e_0\le2+\epsilon<Z^2\).
The same inequality holds for \(k_Q=ZQ\). Since \(k_P,k_Q\le\epsilon\)
initially, the integrating factor for
\(\frac{d}{d\tau}(k_P-\epsilon)\le-Z(k_P-\epsilon)\) gives
\[
k_P,k_Q\le\epsilon,\qquad
P,Q\le\epsilon/4,\qquad
c_P,c_Q\le\epsilon+\epsilon^2/16<1.
\]
By continuity, neither cost can reach \(1\) on this interval, so
the interval cannot reach the later bad point either. The
\(Z>4\) component must therefore end earlier with
\(Z=4\) and \(P,Q\le\epsilon/4\).
For \(Z(\tau_0)<-4\), reverse time and replace \(Z\) by \(-Z\).
The system retains its form, with errors
\((-e_P,-e_Q,e_0)\), and the argument runs toward the earlier bad point.
In every case we obtain an interior \(\tau_*\) with
\(P,Q\le1/100\) and \(|Z|\le4\).

In the coarse box \(P,Q\le1/10,\ |Z|\le5\),
\eqref{eq:gauge-controlled-system} gives
\[
|\dot P|,|\dot Q|\le\tfrac34+\epsilon<1,\qquad
|\dot Z|\le\tfrac1{50}+\tfrac{25}2+\epsilon<13.
\]
Starting at \(\tau_*\), integrate in either direction, stopping at the
first coarse-box exit, a bad endpoint, or distance \(1/100\).
Before that stopping time,
\[
P,Q\le\tfrac1{50},\qquad |Z|\le\tfrac{413}{100},\qquad
c_P,c_Q\le\tfrac1{2500}+\tfrac{413}{5000}=\tfrac{83}{1000}.
\]
These bounds exclude a box exit or a bad endpoint up to and including
distance \(1/100\). Local absolute continuity suffices for the
integrations and comparisons.
\end{proof}

\begin{prop}[Bounded smooth rank-one lifts]
\label{prop:bounded-rank-one-lift}
Let \(G:(0,\delta)\to\R^{p\times q}\), \(p,q\ge1\), be smooth, nonzero
and rank one everywhere, with a smooth-flat zero extension.
After shrinking \(\delta\), there are smooth vectors \(a,b\) on
\((0,\delta)\) such that
\[
G=ab^{\mathsf T},\qquad |a|,|b|\le2,\qquad |a'|,|b'|<1210.
\]
\end{prop}

\begin{proof}
To choose smooth polar data \(G=hnm^{\mathsf T}\) on the whole
punctured interval, set \(h=\|G\|_{\mathrm F}>0\) and
\(\Pi=GG^{\mathsf T}/h^2\).
Solve \(n'=[\Pi',\Pi]n\) with initial value a unit vector in
\(\operatorname{im}\Pi\). This linear equation has a solution on the
whole open interval. Skew-symmetry preserves \(|n|=1\), and
\(\Pi'=[[\Pi',\Pi],\Pi]\) preserves \(\Pi n=n\).
Then \(m=G^{\mathsf T}n/h\) is a smooth unit vector.

Put \(u=|n'|,\ v=|m'|\), and \(\epsilon=10^{-4}\).
Proposition~\ref{prop:radial-first-jet} and
\(2huv=\|P_nG''P_m\|_{\mathrm F}\) allow us to shrink the interval so that
\[
h\le1,\quad \|G'\|_{\mathrm F}\le1,\quad
\|G''\|_{\mathrm F}\le\epsilon,\quad
huv+|h'|\min(u,v)\le\epsilon.
\]
Define \(c_n=hu^2+|h'|u,\ c_m=hv^2+|h'|v\).
Their minimum is at most \(\epsilon\).

Set \(X=G'm,\ Y=(G')^{\mathsf T}n\), and define two smooth branches:
\begin{equation}
B_L=\sqrt{h+|X|^2},\quad A_L=h/B_L,\qquad
A_R=\sqrt{h+|Y|^2},\quad B_R=h/A_R.
\label{eq:good-gauge-branches}
\end{equation}
Orthogonality gives
\[
X=h'n+hn',\quad |X|^2=(h')^2+h^2u^2,\quad
X'=G''m+hv^2n,
\]
and the symmetric identities for \(Y\).
On \(c_m\le1\),
\[
A_L\le\sqrt h\le1,\quad
B_L\le\sqrt h+\|G'\|_{\mathrm F}\le2,\quad A_Lu\le1.
\]
Also,
\[
(B_Lv)^2=hv^2+(|h'|v)^2+(huv)^2
\le1+\epsilon^2/4<4,
\]
since \(hv^2+|h'|v\le1\) and \(huv\le\epsilon/2\).
Differentiating \eqref{eq:good-gauge-branches} gives
\begin{equation}
|B_L'|\le\tfrac12+\|G''\|_{\mathrm F}+hv^2<2,\qquad
|A_L'|\le1+|B_L'|<3.
\label{eq:gauge-branch-bounds}
\end{equation}
Here \(B_L\ge|X|\ge|h'|\) and \(B_L^2\ge h\).
Define \(D_L=A_L-B_L\) and \(D_R=A_R-B_R\).
Then \(|D_L'|<5\) on \(c_m\le1\).
The right branch satisfies the symmetric bounds, including
\(|D_R'|<5\), on \(c_n\le1\).
The formulas remain smooth at \(X=0\) or \(Y=0\), because \(h>0\).

Introduce the increasing coordinate \(d\tau/dx=h^{-1/2}\), whose image
is an open interval \(J\), and set
\[
P=\sqrt h\,u,\qquad Q=\sqrt h\,v,\qquad Z=h'/\sqrt h.
\]
Dots now denote \(\tau\)-derivatives; primes still denote
\(x\)-derivatives. These variables satisfy
\eqref{eq:gauge-controlled-system}. Indeed, where \(u>0\),
\[
e_P=\left\langle n'/u,P_nG''m\right\rangle
=2h'u+hu',
\qquad e_0=n^{\mathsf T}G''m=h''-h(u^2+v^2).
\]
These identities give
\(\dot P=h'u/2+hu'=-3ZP/2+e_P\) and
\(\dot Z=h''-(h')^2/(2h)=P^2+Q^2-Z^2/2+e_0\);
the equation for the other speed follows by symmetry. All errors are bounded by
\(\|G''\|_{\mathrm F}\le\epsilon\).
The speeds are locally Lipschitz, so their derivatives vanish almost
everywhere on their zero sets. Setting the corresponding error to
zero there gives the equations almost everywhere on the whole interval.

Apply Lemma~\ref{lem:gauge-safe-window} to the relatively closed sets
\[
E_n=\{c_n\ge1\},\qquad E_m=\{c_m\ge1\}
\]
in \(J\). Set \(\chi=0\) on \(E_n\) and \(\chi=1\) on \(E_m\).
On each complementary interval with one prescribed endpoint value
or two equal values, extend \(\chi\) constantly. If both sets are
empty take \(\chi=0\). In each gap with opposite labels choose one
safe window and change labels only inside it.

For the transition, take a nonnegative smooth probability kernel
\(\varrho\) supported in \((-1/4,1/4)\), and set
\[
\zeta=\mathbf1_{[-1/2,1/2]}*\varrho,\qquad
\Theta(s)=\int_{-\infty}^s\zeta(t)\,dt.
\]
Then \(0\le\Theta'\le1\), with \(\Theta=0\) for \(s\le-3/4\) and
\(\Theta=1\) for \(s\ge3/4\). On a chosen window use
\(\Theta(100(\tau-\tau_*))\) or its reverse.
The windows are disjoint and have length \(1/50\), so they are locally
finite in \(J\). The transitions stay at distance at least \(1/400\)
from the bad sets. Between two bad points of opposite labels, take
the first point of the second label and the last point of the first
label before it. These points bound a complementary gap with opposite
labels. Thus changes of label occur only in the chosen windows, and
the selector \(\chi\) is smooth across the bad sets, with
\(|\dot\chi|\le100\).

Pull \(\chi\) back to \(x\), and set
\begin{equation}
D=(1-\chi)D_L+\chi D_R,\quad
S=\sqrt{D^2+4h},\quad A=(S+D)/2,\quad B=(S-D)/2.
\label{eq:safe-gauge-imbalance}
\end{equation}
Then \(AB=h\). Outside a transition the selected branch satisfies
the required bounds; within a transition both branches do. For fixed \(x\), the constraints
\(A\max(1,u)\le2,\ B\max(1,v)\le2\) define an interval in \(D\),
since \(A\) increases and \(B\) decreases with \(D\).
Thus \(A,B,Au,Bv\le2\) everywhere.

On a safe window the branch imbalances are
\[
D_L=-\sqrt h\,\frac{Z^2+P^2}{\sqrt{1+Z^2+P^2}},\qquad
D_R=\sqrt h\,\frac{Z^2+Q^2}{\sqrt{1+Z^2+Q^2}}.
\]
Since \(P,Q\le1/50\) and \(|Z|\le413/100\), their difference is at most
\(12\sqrt h\). Hence
\[
|\chi'(D_R-D_L)|\le1200,\qquad |D'|\le1205
\]
on transitions; here \(\chi'=\dot\chi/\sqrt h\).
Differentiating \eqref{eq:safe-gauge-imbalance} gives
\[
A'=\frac{A}{S}D'+\frac{h'}S,\qquad
B'=-\frac{B}{S}D'+\frac{h'}S.
\]
On a transition, \(A/S,B/S\le1\) and
\(|h'|/S\le |Z|/2\le413/200\).
Outside transitions use \eqref{eq:gauge-branch-bounds} directly.
The vectors \(a=An,\ b=Bm\) therefore satisfy
\[
|a'|,|b'|\le1205+\tfrac{413}{200}+2<1210.
\]
Local finiteness in \(\tau\) ensures smoothness off zero even if
infinitely many switches accumulate at zero.
\end{proof}

\begin{thm}[Rank-one factors with rapid first-order decay]
\label{thm:rapid-first-order-splitting}
Let \(F:(0,\delta)\to\R^{p\times q}\) be smooth, nonzero and rank one
everywhere, with a smooth-flat zero extension. After shrinking \(\delta\),
there are smooth factors \(F=ab^{\mathsf T}\) on \((0,\delta)\) such that
\[
|a|+|b|+|a'|+|b'|=O(x^N)\qquad\text{for every }N.
\]
Their zero extensions are \(C^1\), with zero first jets.
The same pair and interval work for every \(N\).
\end{thm}

\begin{proof}
Extend the entries of \(F\) by zero to the negative side and apply
Lemma~\ref{lem:scalar-flat-division} on a neighborhood of zero.
Write \(F=\sigma H\) on the positive side, with \(\sigma>0\) and
\(\sigma,H\) smooth-flat. A second application, to the finite family
consisting of \(\sigma\) and all entries of \(H\), gives
\[
\sigma=\rho s,\qquad H=\rho K,\qquad F=\rho^2G,\quad G=sK.
\]
All these functions are smooth-flat, and \(\rho>0\) on the punctured
interval. Moreover \(G=F/\rho^2\) is nonzero and rank one there.
Proposition~\ref{prop:bounded-rank-one-lift} supplies bounded smooth
factors \(G=\alpha\beta^{\mathsf T}\) with bounded first derivatives.
Set \(a=\rho\alpha,\ b=\rho\beta\).
The identity \(a'=\rho'\alpha+\rho\alpha'\) and its counterpart for
\(b'\) give all the rapid estimates for this same pair of factors.
The limits \(a(x)/x\to0\) and \(a'(x)\to0\), and the analogous
limits for \(b\), give the \(C^1\) zero extensions.
\end{proof}

\subsection{A lower-regularity obstruction}

The next example shows why Theorem~\ref{thm:rapid-first-order-splitting}
needs more than rapid decay of \(F\) and \(F'\).

\begin{example}[A \(C^1\) factorization obstruction]
\label{ex:first-order-nonviability}
The two products in Proposition~\ref{prop:radial-first-jet} can decay
rapidly even when no positive \(C^1\) amplitude \(A\) keeps
\(AU,(h/A)V\) and \(|A'|\) bounded near zero.
For all sufficiently large \(k\), set
\[
r_k=2^{-k},\qquad \Lambda_k=e^{2/r_k^2},\qquad
w_k=e^{-4/r_k^2},\qquad p_k=r_k,\qquad q_k=r_k+4w_k.
\]
Choose \(0\le\chi\le1\) in \(C_c^\infty((-1,1))\), with \(\chi(0)=1\),
and set
\begin{align*}
h(x)&=e^{-3/x^2},\\
U(x)&=1+\sum_k(\Lambda_k-1)\chi((x-p_k)/w_k),\\
V(x)&=1+\sum_k(\Lambda_k-1)\chi((x-q_k)/w_k).
\end{align*}
The supports are pairwise disjoint: the two centers at one scale are
\(4w_k\) apart, and different scales are separated by order \(r_k\gg w_k\).
The sums are locally finite for \(x>0\), and \(\min(U,V)=1\).
On a support associated with \(r_k\), one has \(|x-r_k|\le5w_k\) and
\[
-\frac3{x^2}+\frac2{r_k^2}
=-\frac1{r_k^2}+O(w_k/r_k^3)\le-\frac1{2r_k^2}
\]
for large \(k\). Hence \(hUV=O(x^N)\) for every \(N\), both on and off
the supports. Also \(|h'|\min(U,V)=6x^{-3}e^{-3/x^2}=O(x^N)\).

Suppose a positive punctured \(C^1\) function \(A\) made
\(AU,(h/A)V,|A'|\) bounded by \(C>0\) near zero. The two centers give
\[
A(p_k)\le Ce^{-2/r_k^2},\qquad
A(q_k)\ge C^{-1}e^{-1/r_k^2},
\]
where the second inequality uses \(h(q_k)\ge h(r_k)\). For large \(k\),
the difference is at least \(e^{-1/r_k^2}/(2C)\). The mean value theorem
therefore gives
\[
\sup_{[p_k,q_k]}|A'|
\ge\frac{e^{3/r_k^2}}{8C}\longrightarrow\infty,
\]
a contradiction. Thus no positive amplitude satisfies these three bounds
on a full neighborhood of zero.

To realize the same obstruction by a matrix curve, choose punctured
primitives \(\varphi'=U\), \(\psi'=V\), and put
\[
n=(\cos\varphi,\sin\varphi),\qquad
m=(\cos\psi,\sin\psi),\qquad F=hnm^{\mathsf T}.
\]
The matrix is smooth and rank one off zero. Since
\[
\|F'\|_{\mathrm F}^2=(h')^2+h^2U^2+h^2V^2,
\]
both \(F\) and \(F'\) vanish faster than every power. Its zero extension
is therefore \(C^1\). Nevertheless it has no factorization
\(F=ab^{\mathsf T}\) with \(a,b\) extending \(C^1\) at zero.
Indeed, rank-one uniqueness gives \(A=|a|>0\), \(B=|b|=h/A\) on the
punctured interval and constant compatible signs in \(a=\pm An\),
\(b=\pm Bm\). Here \(|n'|=U\) and \(|m'|=V\), so
\[
|A'|\le|a'|,\qquad AU\le|a'|,\qquad BV\le|b'|.
\]
The derivatives of \(C^1\) factors are bounded near zero, contradicting
the amplitude obstruction. This argument also applies when \(a(0)=0\),
since it differentiates the norm only on the punctured interval.

The same data force a loss of second-order regularity. For any realization
of the prescribed \(h,U,V\), the exact identity
\[
n^{\mathsf T}F''m=h''-h\bigl(|n'|^2+|m'|^2\bigr)
\]
forces \(F''\) to be unbounded: at \(p_k\), \(U=\Lambda_k>1\) implies
\(|n'|=\Lambda_k\), and \(h|n'|^2=e^{1/r_k^2}\), while \(h''\) is
rapidly small. Thus every realization fails to be \(C^2\), including the
displayed \(2\times2\) matrix curve over a one-dimensional base.
\end{example}

\section{Positive Gram factorizations}
\label{sec:positive}

We first estimate the jets of a local Gram factor at its center.
In rank one we then obtain a single pair of columns with
first- and second-derivative bounds along the interval.

\subsection{Positive jets with a fixed column count}
\label{sec:positive-jets}

\begin{prop}[Local positive Gram jets]
\label{prop:positive-gram-jets}
Let \(G\in C^\infty((-\epsilon,\epsilon),
\operatorname{Sym}_p^+(\R))\) be flat at zero and have constant
positive rank off zero. For every \(m\geq1\) and
\(0<|x|<\epsilon/2\), there is a smooth factor
\(C_{x,m}\) with \(2p\) real columns on
\(J_x=(x-|x|/4,x+|x|/4)\), satisfying
\(C_{x,m}C_{x,m}^{\mathsf T}=G\).
Put \(r=|x|/4\) and
\[
E_{x,m}=
\sum_{j=0}^{2m-1}
  \frac{\|G^{(j)}(x)\|_{\rm op}}{j!}r^j
+\frac{r^{2m}}{(2m)!}
  \sup_{|t|\leq r}\|G^{(2m)}(x+t)\|_{\rm op}.
\]
There are constants \(K_{p,m,j}\), independent of \(x\), such that
\begin{equation}
\|C_{x,m}^{(j)}(x)\|_{\rm F}
\leq K_{p,m,j}r^{-j}\sqrt{E_{x,m}},
\qquad 0\leq j\leq m.
\label{eq:positive-gram-jet-cost}
\end{equation}
For fixed \(m\), the jets at the centers \(x\) thus decay
faster than every power of \(|x|\) as \(x\to0\).
\end{prop}

\begin{proof}
Write \(E=E_{x,m}\) and
\[
M=\frac1{(2m)!}
   \sup_{|t|\leq r}\|G^{(2m)}(x+t)\|_{\rm op},\qquad
c=2Er^{-2m}.
\]
The repaired polynomial
\[
P(t)=\sum_{j=0}^{2m-1}\frac{G^{(j)}(x)}{j!}t^j
                                      +ct^{2m}I_p
\]
satisfies \(P(t)\geq E(t/r)^{2m}I_p\) on all of \(\R\).
Inside the window this follows from Taylor's remainder and
\(G\geq0\); outside it, the top even term dominates all lower
monomials combined. Also
\(\sup_{[-r,r]}\|P\|_{\rm op}\leq3E\).

The matrix Fej\'er--Riesz theorem
\cite[Theorem~2.1, preprint p.~4]{DritschelRovnyak2010}
gives \(P=QQ^T\) with a real \(p\times2p\) polynomial \(Q\)
of degree at most \(m\). To pass from the unit circle to the
real line, substitute \(\zeta=(t-i)/(t+i)\). Then
\(P(t)/(1+t^2)^m\) is a nonnegative Laurent polynomial of
bandwidth \(m\), with positivity at the omitted point by
continuity. Multiplying its same-size complex polynomial
factor by \((t+i)^m\) gives \(H^*H=P\).
Writing \(H=A+iB\), take \(Q=[A^T\ B^T]\).
This factorization also applies when \(P\) is singular at
some points.

On the window, the identity
\(\|Q(t)\|_{\rm F}^2=\operatorname{tr}P(t)\leq3pE\)
and polynomial interpolation at fixed scaled nodes give
\[
\|Q^{(j)}(0)\|_{\rm F}
\leq D_{m,j}r^{-j}\sqrt{3pE},\qquad 0\leq j\leq m.
\]
Let \(\Pi(t)\) be the range projector of \(G(x+t)\) and
set \(Z=(I-\Pi)Q\). Then
\[
\|Z(t)\|_{\rm F}^2
=\operatorname{tr}((I-\Pi)(P-G(x+t))(I-\Pi))
\leq p(c+M)|t|^{2m}.
\]
Thus \(Z^{(j)}(0)=0\) for \(j<m\), and
\[
\|Z^{(m)}(0)\|_{\rm F}
\leq m!r^{-m}\sqrt{3pE}.
\]
Choose a smooth orthonormal range frame \(U\) on a neighborhood
of the closed window, and put
\[
g=U^TG(x+t)U,\qquad h=U^TP(t)U.
\]
Both matrices are positive definite on the entire window;
for \(h\), use the polynomial lower bound off the center
and \(h(0)=g(0)>0\). Define
\[
\Gamma=Ug^{1/2}h^{-1/2}U^TQ.
\]
With the square roots in this order, congruence gives
\(\Gamma\Gamma^T=G(x+t)\).
Since \(h-g=t^{2m}E_1(t)\), the mean-value formula for
the smooth map \(A\mapsto A^{-1/2}\) on the positive-definite
cone gives \(g^{1/2}h^{-1/2}-I=t^{2m}E_2(t)\).
Consequently
\[
\Gamma=Q-Z+t^{2m}E_3(t)
\]
with smooth remainders whose bounds may depend on \(x\).
Set \(C_{x,m}(x+t)=\Gamma(t)\). The last term vanishes through
order \(m\) at the center, so the estimates for \(Q,Z\) give
\eqref{eq:positive-gram-jet-cost}. Each fixed derivative of \(G\)
decays rapidly throughout the window since \(|x+t|\asymp|x|\).
\end{proof}

The identity
\(\|C_{x,m}(y)\|_{\rm F}^2=\operatorname{tr}G(y)\)
controls the values on the whole window. The derivative estimates
hold at the center, where the correction has vanishing jets.
We next compare factors defined on an entire punctured interval.

\subsection{Two-column compression}
\label{sec:positive-compression}

\begin{prop}[Two-column compression in order two]
\label{prop:positive-c2-compression}
Suppose \(G=s^2nn^T\) is a smooth-flat positive semidefinite curve of rank one
on a punctured interval, with \(s>0\) and \(n\) a smooth unit
range vector there. Every finite-column positive \(C^2\)
factor \(C\), \(CC^T=G\), can be replaced on each entire
punctured side by a two-column \(C^2\) factor \(\widetilde C\)
such that
\begin{equation}
\|\widetilde C\|_{\rm F}=\|C\|_{\rm F},\qquad
\|\widetilde C'\|_{\rm F}=\|C'\|_{\rm F},\qquad
\|\widetilde C''\|_{\rm F}\leq\|C''\|_{\rm F}.
\label{eq:positive-c2-compression}
\end{equation}
It preserves a \(C^2\) extension through zero and any available
rapid derivative bounds through order two.
\end{prop}

\begin{proof}
First, every \(C^1\) vector curve \(v\) on an interval has a
signed \(C^1\) norm \(h\), with \(h^2=|v|^2\) and
\(|h'|\leq|v'|\). On each component of the complement of
\(\{v=v'=0\}\), the zeros of the curve are nondegenerate and
locally finite; flip the sign of \(|v|\) across each of them.
At a point \(a\) of the remaining closed set,
\(|h(t)|=o(|t-a|)\) and the derivative bound tends to zero.
Hence the zero extension is \(C^1\) there, even at
accumulated zeros and on zero intervals.

Positivity puts every column of \(C\) in the range line, so
\(C=nsq^T\) with \(q\) a \(C^2\) internal unit vector.
Set
\[
u^2=|n'|^2,\qquad
T=2s'n'+s(I-nn^T)n'',\qquad
Z=2s'q'+s(q''+|q'|^2q).
\]
Orthogonal decomposition gives
\[
\begin{aligned}
\|C'\|_{\rm F}^2&=(s')^2+s^2u^2+s^2|q'|^2,\\
\|C''\|_{\rm F}^2
 &=|T|^2+(s''-su^2-s|q'|^2)^2
                +4s^2u^2|q'|^2+|Z|^2.
\end{aligned}
\]
Choose a signed \(C^1\) norm \(h\) of \(q'\), integrate
\(\phi'=h\), and replace \(q\) by \((\cos\phi,\sin\phi)\).
The first three terms in the second-derivative identity are unchanged.
The new last term, \((2s'h+sh')^2\), is at most \(|Z|^2\).
Where \(q'\ne0\) it is the square of one component of \(Z\).
At zero speed, the signed-norm construction gives equality.
This proves \eqref{eq:positive-c2-compression} everywhere.

If \(C\) extends \(C^2\), its rapidly small values force its
jets through order two at zero to vanish. The norm comparisons,
followed by integration, give the same zero extension for
\(\widetilde C\). The two sides have matching zero jets;
their phase constants need not agree.
\end{proof}

For two columns, the momentum \(j=s^2\phi'\) makes the
derivative compatibility condition explicit:
\begin{equation}
\|C''\|_{\rm F}^2
=|T|^2+
 \left(s''-su^2-\frac{j^2}{s^3}\right)^2
 +4u^2\frac{j^2}{s^2}
 +\frac{(j')^2}{s^2}.
\label{eq:positive-gram-momentum}
\end{equation}
The local jet bound controls the pointwise minimum of the
algebraic terms. A factorization on an interval also requires
control of \(j'\).
For example, when \(n\) is constant and \(s=e^{-1/t^2}\),
every sufficiently small nonzero center admits a local factor
with \(C''=0\) there.
Yet no finite-column positive \(C^2\) lift through zero can
satisfy \(\|C''(t)\|_{\rm F}\leq\lambda s''(t)\) throughout a
punctured neighborhood with \(0<\lambda<1\). Indeed, for \(t>0\)
Taylor's integral formula would give
\[
s(t)=\|C(t)\|_{\rm F}
\leq\int_0^t(t-r)\|C''(r)\|_{\rm F}\,dr
\leq\lambda s(t).
\]
The one-column lift \(sn\) attains \(\lambda=1\).

\subsection{Positive rank-one factorization in order two}
\label{sec:positive-c2}

To control \(j'\) in \eqref{eq:positive-gram-momentum}, we combine
a scalar momentum from a sum of two squares with a geometric
momentum from the motion of the range line.

\begin{prop}[Two-column positive \(C^2\) factors]
\label{prop:positive-c2-existence}
Let \(I\) be an open real interval containing zero, and let
\(G:I\to\operatorname{Sym}_p^+(\R)\), \(p\geq1\), be smooth
and flat at zero. Suppose \(G(x)\) is nonzero of rank one
for every \(x\neq0\). There is
\(C\in C^2(I;\R^{p\times2})\) such that
\begin{equation}
G=CC^T,\qquad
\|C^{(j)}(x)\|_{\rm F}=O(|x|^N)
\quad(j=0,1,2;\ N\geq0).
\label{eq:positive-c2-existence}
\end{equation}
The same two columns work on the original interval for
every \(N\). They may additionally be chosen smooth on
\(I\setminus\{0\}\).
\end{prop}

\begin{proof}
\emph{Pointwise control.}
Put \(s=\sqrt{\operatorname{tr}G}\), and choose a smooth
unit range vector \(n\) on each punctured side, so that
\(G=s^2nn^T\). All polar data below are used only where
\(s>0\). Set
\[
T=2s'n'+s(I-nn^T)n'',\qquad
X=s'',\qquad Y=s|n'|^2,
\]
\[
\mu(X,Y)=
\min_{w\geq0}\bigl((X-Y-w)^2+4Yw\bigr)
=
\begin{cases}
(X-Y)^2,&X\leq3Y,\\
4Y(X-2Y),&X>3Y,
\end{cases}
\]
and \(M=|T|^2+\mu(X,Y)\).
The orthogonal decomposition in the proof of
Proposition~\ref{prop:positive-c2-compression} shows
that \(M\) is a lower bound for the squared second-derivative
norm of every local positive Gram factor. Two-column jets
attain it: prescribe
\(\phi'=\sqrt{w/s}\) and
\(\phi''=-2s'\phi'/s\) at the center, with \(w\) a minimizer.
Applying Proposition~\ref{prop:positive-gram-jets} at order two
therefore gives
\[
0\leq M(x)\leq B(x)^2,\qquad
B(x)=O(|x|^N)\quad\hbox{for every }N.
\]
We use the local factors only through this bound.

\emph{Scalar and geometric momenta.}
Apply Bony's theorem once, at \(m=3\), to
\(\operatorname{tr}G\) on \(I\)
\cite[Theorem~1, p.~619]{Bony2005}. It gives one
\(v=(v_1,v_2)\in C^3(I;\R^2)\) with \(|v|=s\).
Since \(s\) decays rapidly and \(v'''\) is bounded near zero,
the first two derivatives of \(v\) also decay rapidly. Indeed,
three-point Taylor formulas give, for \(j=1,2\),
\[
|v^{(j)}(x)|
\leq C_j\left(
h^{-j}\max_{i=0,1,2}|v(x+ih)|
+h^{3-j}\sup|v'''|
\right).
\]
For each required decay exponent, choose
\(h=|x|^L/4\) with sufficiently large \(L>1\); the sample
points stay on the same side of zero, with absolute value
comparable to \(|x|\). The same Bony pair therefore
satisfies all of these decay estimates.

Define its scalar momentum by
\[
Q=\det(v,v')=s^2\det(v/s,(v/s)').
\]
Then \(Q\in C^2(I)\), \(Q'=\det(v,v'')\), and
\[
|v''|^2
=\left(X-\frac{Q^2}{s^3}\right)^2
+\left(\frac{Q'}s\right)^2.
\]
In particular \(|Q'|/s\leq|v''|\).

Apply the signed-norm construction from the proof of
Proposition~\ref{prop:positive-c2-compression} to \(n'\),
so that \(h^2=|n'|^2\), and put \(P=s^2h\).
Off zero,
\[
\frac{P^2}{s^3}=Y,\qquad \frac{|P'|}{s}\leq|T|.
\]
Away from zero speed, the last quotient is the absolute
value of one component of \(T\). At a zero of \(n'\),
the signed-norm construction gives
\(|h'|=|n''|\), while \(T=sn''\), so the inequality
also holds there. Moreover,
\[
\|G'\|_{\rm F}^2=((s^2)')^2+2P^2,\qquad
|P'|\leq sB.
\]
Thus \(P,P'\) are rapidly small, and the choices on the two
sides extend to one \(C^1(I)\) function with
\(P(0)=P'(0)=0\).

\emph{Selecting the momentum.}
Let \(\chi=1\) on \([0,1/8]\) and \(\chi=0\) on
\([1/4,\infty)\); on the intervening interval, set
\[
\chi(r)=1-3z^2+2z^3,\qquad z=8r-1.
\]
This cutoff is \(C^1\), with \(0\leq\chi\leq1\) and
\(|\chi'|\leq12\). Define
\begin{equation}
\Phi(q,p)=
\begin{cases}
q\chi(p^2/q^2),&q\neq0,\\
0,&q=0.
\end{cases}
\label{eq:positive-c2-cutoff}
\end{equation}
Off the origin it is \(C^1\), with
\[
\partial_q\Phi=\chi-2r\chi',\qquad
\partial_p\Phi=2(p/q)\chi',\qquad r=p^2/q^2.
\]
These partial derivatives are bounded by \(7\) and \(12\),
so \(\|D\Phi\|\leq\sqrt{193}<14\). Near a point with
\(q=0,p\neq0\), the map is identically zero.
It is also signed degree-one homogeneous and satisfies
\(|\Phi(q,p)|\leq|(q,p)|\).

For every \(C^1\) arc \(z\), these facts imply
\[
\Phi\circ z\in C^1,\qquad
|(\Phi\circ z)'|\leq14|z'|.
\]
By signed homogeneity, the derivative at a zero of the arc
is \(\Phi(z')\).
If \(z'\neq0\) there, continuity of that derivative follows
from \(D\Phi(\lambda v)=D\Phi(v)\) for \(\lambda\neq0\)
and \(D\Phi(v)v=\Phi(v)\).
If \(z'=0\) there, the derivative bound gives continuity.
This also covers accumulating zeros of the arc.

We next bound the algebraic terms in \eqref{eq:positive-gram-momentum}.
For \(X\in\R\) and \(Y,Z\geq0\), set \(e=X-Z\) and
\(w=Z\chi(Y/Z)^2\) if \(Z>0\), and \(w=0\) otherwise.
Then
\begin{equation}
(X-Y-w)^2+4Yw
\leq714\bigl(\mu(X,Y)+e^2\bigr).
\label{eq:positive-c2-selection}
\end{equation}
We verify this by cases. If \(Z=0\), the left side is
bounded by \(\mu\) when \(X\leq3Y\), and by \(e^2\)
otherwise. Suppose \(Z>0\). If \(Y\leq Z/8\), then
\(w=Z\) and the left side is at most
\(2e^2+(17/4)YZ\).
For \(|e|\leq Z/4\), one has \(X>3Y\) and
\(\mu\geq2YZ\), giving \(2e^2+(17/8)\mu\).
For \(|e|>Z/4\), use \(YZ<2e^2\).
If \(Z/8\leq Y\leq Z/4\), the bound \(0\leq w\leq Z\)
gives \(2e^2+(89/8)Z^2\).
For \(|e|\geq Z/8\), this is at most \(714e^2\).
Otherwise, \(X>7Z/8>3Y\) and
\(\mu\geq3Z^2/16\), giving \(2e^2+(178/3)\mu\).
Finally, if \(Y\geq Z/4\), then \(w=0\).
For \(X\leq3Y\), the left side equals \(\mu\).
For \(X>3Y\), it is at most \(X^2\), hence at most
\(4e^2\) if \(|e|\geq X/2\).
Otherwise, \(Z>X/2\), \(Y\geq Z/4>X/8\), and
\(X-2Y>X/3\), so \(\mu>X^2/6\).
All coefficients in these bounds are at most \(714\).

\emph{Construction of the factor.}
Take the \(C^1(I)\) momentum \(J=\Phi(Q,P)\).
The arc estimate gives
\[
\left(\frac{J'}s\right)^2
\leq196\left(\left(\frac{Q'}s\right)^2+|T|^2\right).
\]
In \eqref{eq:positive-c2-selection}, take
\(Z=Q^2/s^3\), which makes \(w=J^2/s^3\);
the \(Q=0\) case is exactly its \(Z=0\) case.
On each side of zero, choose a primitive
\(\phi'=J/s^2\), and set
\(C=sn(\cos\phi,\sin\phi)\). It is an exact
two-column \(C^2\) Gram factor there.
Equation~\eqref{eq:positive-gram-momentum} gives
\begin{equation}
\begin{aligned}
\|C''\|_{\rm F}^2
&\leq197|T|^2+714\mu
       +714(X-Z)^2+196(Q'/s)^2\\
&\leq714\bigl(M+|v''|^2\bigr).
\end{aligned}
\label{eq:positive-c2-energy}
\end{equation}
Thus \(C''\) is rapidly small, as is \(\|C\|_{\rm F}=s\).
Taylor's formula with increment \(|x|/2\) on the same
punctured side gives rapid decay of \(C'\).
Thus the two columns extend by zero to \(C^2\) curves
with vanishing two-jets.

\emph{Punctured smoothing.}
Write \(a=sn\), which is smooth off zero.
Fine \(C^2\) approximation of the phase gives a
smooth \(\psi\) with arbitrarily prescribed positive
continuous bounds on \(|\psi^{(j)}-\phi^{(j)}|\), \(j\leq2\).
This follows by mollifying on the compact supports of a
locally finite partition of unity.
To absorb the possibly large polar derivatives, put
\[
K=(1+|a|+|a'|+|a''|)
  (1+|\phi'|+|\phi''|+|\phi'|^2),
\qquad \rho=e^{-1/x^2},
\]
and choose all three phase errors below \(\rho/(4K)\).
The product rule shows that replacing \(C\) by
\(a(\cos\psi,\sin\psi)\) changes each derivative
through order two by at most \(\rho/2\).
This preserves the Gram identity and the rapid decay through
order two, and gives smooth columns off zero.
\end{proof}

Two columns are optimal in Proposition~\ref{prop:positive-c2-existence}.
Glaeser's smooth function \(f\) is flat at zero and positive elsewhere,
and \((\sqrt f\,)''\) is unbounded along \(1/n\)
\cite[pp.~206--207]{Glaeser1963}. A single \(C^2\) column for
\(\operatorname{diag}(f,0,\ldots,0)\) would have first entry
\(\pm\sqrt f\) with constant sign on the positive half-line.

\section{Positive Hilbert factors from six derivatives}
\label{sec:hilbert}

Compressing the second jets to a finite-dimensional space lets us
apply the momentum construction in an arbitrary real Hilbert space.

\begin{prop}[Two positive \(C^2\) Hilbert columns]
\label{prop:hilbert-positive-c2}
Let \(\mathcal H\) be any real Hilbert space, and
let \(I\) be an open real interval containing zero.
Suppose
\[
G:I\longrightarrow\mathcal L_2(\mathcal H,\mathcal H)
\]
is self-adjoint and positive semidefinite, smooth
off zero, \(C^6\) through zero, and nonzero of rank
one for \(x\ne0\). If
\(\|G(x)\|_{\rm HS}=O(|x|^N)\) for every \(N\), then
there is
\(C\in C^2(I;\mathcal L_2(\R^2,\mathcal H))\) with
\begin{equation}
G=CC^*,\qquad
\|C^{(j)}(x)\|_{\rm HS}=O(|x|^N)
\quad(j=0,1,2;\ N\geq0).
\label{eq:hilbert-positive-c2}
\end{equation}
The same two columns work on the original interval
and may be chosen smooth off zero.
The Hilbert space \(\mathcal H\) may be nonseparable.
\end{prop}

\begin{proof}
If a Banach-valued curve \(X\) is \(C^r\) through zero
and rapidly small in value, Taylor interpolation at
\(r\) nodes on the same side of zero gives,
for \(j<r\),
\begin{equation}
\|X^{(j)}(x)\|
\leq C_{r,j}
\left(h^{-j}\max_{0\leq i<r}\|X(x\pm ih)\|
       +h^{r-j}\sup\|X^{(r)}\|\right).
\label{eq:rapid-value-interpolation}
\end{equation}
The sign is that of \(x\), and the supremum is
over the node interval.
Take \(h=|x|^L/(2r)\), with arbitrarily large
fixed \(L\). The nodes are comparable to
\(|x|\), and the top derivative is bounded
near zero. Thus every \(X^{(j)}\), \(j<r\),
is rapid. The value assumption also forces
every available Taylor coefficient at zero
to vanish.

In particular, \(G^{(j)}\) is rapidly small for
\(j\leq5\), and \(G^{(6)}(x)\to0\).
On either punctured side, set
\(f=\|G\|_{\rm HS}>0\) and \(\Pi=G/f\).
With a unit range vector as initial value, the equation
\(n'=[\Pi',\Pi]n\) has a smooth solution on that whole side.
As in Proposition~\ref{prop:bounded-rank-one-lift},
\(|n|=1\) and \(\Pi n=n\).
Thus \(G=fnn^*\).

The finite tensor expansion of \(G^{(j)}\)
has range and corange in
\(\Span(n,\ldots,n^{(j)})\), of dimension at
most \(j+1\). Taking the trace of this finite
sum gives
\begin{equation}
f^{(j)}=\operatorname{tr}G^{(j)},\qquad
|f^{(j)}|\leq\sqrt{j+1}\|G^{(j)}\|_{\rm HS}.
\label{eq:hilbert-trace-jets}
\end{equation}
Hence \(f^{(j)}\) is rapid for \(j\leq5\) and
\(f^{(6)}\to0\). The zero extension of \(f\) is therefore
\(C^6\): at each order below six, rapid decay makes the
difference quotient at zero tend to zero.

It remains to obtain a dimension-free local
second-jet bound. Choose \(\delta>0\) with
\([-2\delta,2\delta]\subset I\). For
\(0<|x|<\delta\), put \(r=|x|/4\) and
\begin{equation}
\begin{aligned}
E_{\mathcal H}(x)
&=\sum_{j=0}^3\frac{r^j}{j!}
                 \|G^{(j)}(x)\|_{\rm HS}
 +\frac{r^4}{24}
        \sup_{|t|\leq r}\|G^{(4)}(x+t)\|_{\rm HS},\\
B_{\mathcal H}(x)&=18r^{-2}\sqrt{E_{\mathcal H}(x)}.
\end{aligned}
\label{eq:hilbert-local-budget}
\end{equation}
Both quantities are rapid.
Freeze the subspace
\(E_x=\Span(n,n',n'')(x)\), of dimension
\(d_x\leq3\), and compress to
\[
A(t)=P_{E_x}G(x+t)P_{E_x}.
\]
This curve is positive semidefinite on \([-r,r]\) and
has rank one near the center. It may vanish elsewhere
in the window.

The quartic polynomial
\begin{equation}
\mathcal P(t)=
\sum_{j=0}^3\frac{A^{(j)}(0)}{j!}t^j
       +2E_{\mathcal H}r^{-4}t^4I_{E_x}
\label{eq:hilbert-local-repair}
\end{equation}
is positive semidefinite on the entire real
line: on the window, its difference from \(A\)
lies between \(E_{\mathcal H}r^{-4}t^4I\)
and \(3E_{\mathcal H}r^{-4}t^4I\), and outside
the window, the quartic term dominates the
norm of the cubic Taylor polynomial.
The real polynomial factorization used in
Proposition~\ref{prop:positive-gram-jets} gives
\(\mathcal P=QQ^*\), with \(2d_x\leq6\)
real columns of degree at most two.
Since
\(\sup_{|t|\leq r}\|Q(t)\|_{\rm HS}
\leq3\sqrt{E_{\mathcal H}}\),
quadratic interpolation gives
\[
\|Q''(0)\|_{\rm HS}
\leq12r^{-2}\sqrt{E_{\mathcal H}}.
\]

Near the center, let \(\pi(t)\) be the range
projection of \(A(t)\). The normal part \(R=(I-\pi)Q\)
satisfies
\[
\|R(t)\|_{\rm HS}^2
\leq9E_{\mathcal H}r^{-4}t^4.
\]
Thus \(R(0)=R'(0)=0\) and
\(\|R''(0)\|_{\rm HS}
\leq6r^{-2}\sqrt{E_{\mathcal H}}\).
The Gram matrix of \(\pi Q\) differs from \(A\)
by \(e(t)\pi\), where \(e=O(t^4)\).
Writing \(A=\alpha(t)\pi\) with \(\alpha(0)>0\),
multiply \(\pi Q\) by
\(\sqrt{\alpha/(\alpha+e)}=1+O(t^4)\).
The product is an exact local factor of \(A\)
with second center derivative bounded by
\(B_{\mathcal H}\).

Let \(\iota:E_x\hookrightarrow\mathcal H\) be the inclusion.
For \(u(t)=P_{E_x}n(x+t)\), the operator
\begin{equation}
L(t)=\iota+
\frac{(n(x+t)-u(t))u(t)^*}{\|u(t)\|^2}
\label{eq:hilbert-local-lift}
\end{equation}
maps \(u(t)\) to \(n(x+t)\).
The correction \(L-\iota\) has zero jets
through order two at the center.
Applying the operator to the local factor thus gives an exact
factor of \(G\) with the same jets through order two at the center.

Consequently the scalar minimum \(M\)
in the proof of
Proposition~\ref{prop:positive-c2-existence}
satisfies \(M\leq B_{\mathcal H}^2\).
Bony's theorem at \(m=3\), applied to
\(f\in C^6(I)\), gives one pair
\(v\in C^3(I;\R^2)\) with \(|v|^2=f\).
The pair's first two derivatives are rapid by
\eqref{eq:rapid-value-interpolation}.

The remaining momentum construction from the proof of
Proposition~\ref{prop:positive-c2-existence} is dimension-free.
The signed \(C^1\) norm of \(n'\) also exists for Hilbert-valued curves.
At a nondegenerate zero its derivative has absolute value equal to the
norm of \(n''\); at a degenerate zero the derivative tends to zero
because its absolute value is bounded by \(\|n''\|\). All orthogonal tensor
decompositions and scalar inequalities in
that proof are unchanged. Near zero,
\eqref{eq:positive-c2-energy} becomes
\[
\|C''\|_{\rm HS}^2
\leq714\bigl(B_{\mathcal H}^2+|v''|^2\bigr).
\]
Since \(\|C\|_{\rm HS}=\sqrt f\), Taylor interpolation gives rapid
decay of \(C'\). The two columns thus extend by zero to \(C^2\)
curves. As before, approximate the scalar phase with tolerances
weighted by the Hilbert norms of \(sn\) and its first two derivatives.
This gives smooth columns off zero while preserving the Gram identity
and rapid decay through order two.
\end{proof}

For signed inputs we apply the proposition to a positive
rank-one completion.

\begin{cor}[Signed factorization from positive completion]
\label{cor:conditional-positive-completion}
Let \(H\) be a real Hilbert space, let \(p\geq1\), and let
\(I\) be an open real interval containing zero.
Let \(F:I\to\mathcal L_2(H,\R^p)\) be smooth-flat
at zero and nonzero of rank one off zero.
Set \(P_F=FF^*/\|F\|_{\rm HS}^2\) off zero.
If a positive scalar \(\gamma\), smooth off zero,
makes
\begin{equation}
\mathcal G_\gamma=
\begin{pmatrix}
\gamma P_F&F\\
F^*&\gamma^{-1}F^*F
\end{pmatrix}
\label{eq:positive-completion}
\end{equation}
\(C^6\) through zero with rapidly small values,
then \(F=CD^*\) on \(I\). Each factor has two \(C^2\)
columns that decay rapidly through order two. The columns
of \(C(x)\) lie in \(\operatorname{im}F(x)\), and those of
\(D(x)\) lie in \(\operatorname{im}F(x)^*\).
\end{cor}

\begin{proof}
Off zero, write \(F=\sigma nm^*\) with
unit \(n,m\). Then \(\mathcal G_\gamma\)
is the positive rank-one outer product of
\((\sqrt\gamma\,n,\sigma m/\sqrt\gamma)\).
Apply Proposition~\ref{prop:hilbert-positive-c2}
on \(\R^p\oplus H\) and take the two blocks
of the resulting Gram factor. Off zero its columns lie in
the rank-one range of \(\mathcal G_\gamma\), giving both
range inclusions. At zero all columns vanish.
\end{proof}

Does every smooth-flat signed rank-one curve as above admit a
positive \(\gamma\), smooth off zero, for which
\eqref{eq:positive-completion} is \(C^6\) through zero and
decays faster than every power there?

\section*{Acknowledgments}

The author used AI tools to develop arguments, draft and revise the
manuscript, and check proofs and references. The author takes
responsibility for the mathematical content.


\begin{thebibliography}{TM70}
\small\raggedright
\bibitem[Bon05]{Bony2005}
Jean-Michel Bony.
Sommes de carr\'es de fonctions d\'erivables.
\emph{Bull. Soc. Math. France} \textbf{133} (2005), no.~4, 619--639.
\href{https://doi.org/10.24033/bsmf.2499}{doi:10.24033/bsmf.2499}.

\bibitem[DR10]{DritschelRovnyak2010}
Michael A. Dritschel and James Rovnyak.
The operator Fej\'er--Riesz theorem.
In \emph{A Glimpse at Hilbert Space Operators: Paul R. Halmos in Memoriam},
Oper. Theory Adv. Appl. \textbf{207} (2010), 223--254.
\href{https://doi.org/10.1007/978-3-0346-0347-8_14}{doi:10.1007/978-3-0346-0347-8\_14}.
\href{https://arxiv.org/abs/0903.3639v1}{arXiv:0903.3639v1}.

\bibitem[Gla63]{Glaeser1963}
Georges Glaeser.
Racine carr\'ee d'une fonction diff\'erentiable.
\emph{Ann. Inst. Fourier (Grenoble)} \textbf{13} (1963), no.~2, 203--210.
\href{https://doi.org/10.5802/aif.146}{doi:10.5802/aif.146}.

\bibitem[KS23]{KorobenkoSawyer2023}
Lyudmila Korobenko and Eric Sawyer.
Sums of squares I: Scalar functions.
\emph{J. Funct. Anal.} \textbf{284} (2023), no.~6, 109827.
\href{https://doi.org/10.1016/j.jfa.2022.109827}{doi:10.1016/j.jfa.2022.109827}.
\href{https://arxiv.org/abs/2107.12840v4}{arXiv:2107.12840v4}.

\bibitem[KS24]{KorobenkoSawyer2024}
Lyudmila Korobenko and Eric Sawyer.
Sums of squares III: Hypoellipticity in the infinitely degenerate regime.
\emph{Rev. Mat. Iberoam.} \textbf{40} (2024), no.~4, 1249--1292.
\href{https://doi.org/10.4171/RMI/1482}{doi:10.4171/RMI/1482}.

\bibitem[Nag73]{Nagel1973}
Alexander Nagel.
Factorization of flat functions.
\emph{Indiana Univ. Math. J.} \textbf{22} (1973), no.~9, 801--806.
\href{https://doi.org/10.1512/iumj.1973.22.22066}{doi:10.1512/iumj.1973.22.22066}.

\bibitem[Nic06]{Nicolaescu2006}
Liviu I. Nicolaescu.
\href{https://academicweb.nd.edu/~lnicolae/Micro.pdf}{\emph{Microlocal
Investigations of Shape}}. Lecture notes, 2006.

\bibitem[PR16]{ParusinskiRainer2016}
Adam Parusi\'nski and Armin Rainer.
Lifting differentiable curves from orbit spaces.
\emph{Transform. Groups} \textbf{21} (2016), no.~1, 153--179.
\href{https://doi.org/10.1007/s00031-015-9346-5}{doi:10.1007/s00031-015-9346-5}.
\href{https://arxiv.org/abs/1406.2485v3}{arXiv:1406.2485v3}.

\bibitem[Ste23]{Steffens2023}
Pelle Steffens.
\emph{Derived \(C^\infty\)-geometry I: Foundations}.
2023. \href{https://arxiv.org/abs/2304.08671v2}{arXiv:2304.08671v2}.

\bibitem[TM70]{TougeronMerrien1970}
Jean-Claude Tougeron and Jean Merrien.
Id\'eaux de fonctions diff\'erentiables. II.
\emph{Ann. Inst. Fourier (Grenoble)} \textbf{20} (1970), no.~1, 179--233.
\href{https://doi.org/10.5802/aif.341}{doi:10.5802/aif.341}.

\bibitem[Zen26]{ZengPlanar2026}
Qingyun Zeng.
\emph{Nonflatness of the planar coordinate projection}.
Companion manuscript, 2026.
\end{thebibliography}
\end{document}